\documentclass[11pt,letterpaper,reqno,twoside]{amsart}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[letterpaper,hcentering,textwidth=450bp,textheight=630bp,top=78bp,headheight=12bp,headsep=16.5bp,footskip=19bp]{geometry}
\usepackage{xcolor}
\definecolor{link}{rgb}{0,.39,.40}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,urlcolor=link,citecolor=black,linkcolor=black]{hyperref}
\hypersetup{pdftitle={Counterexamples to the Carnahan–Urano conjecture},pdfauthor={Tomi Blanchard and Selim Chehimi},pdfsubject={Integral Moonshine and the Green ring.},pdfkeywords={Moonshine, Monster, Green rings, integral vertex operator algebras, Hauptmodul},pdfdisplaydoctitle=true}
\makeatletter
\def\@setauthors{\begingroup\centering\normalfont\large
Tomi Blanchard and Selim Chehimi\par\endgroup}
\def\@settitle{\vspace*{-31bp}\begin{center}\large\bfseries\@title\end{center}}
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\normalfont\scriptsize\hfil Counterexamples to the Carnahan--Urano conjecture\hfil\llap{\thepage}}
\def\@evenhead{\normalfont\scriptsize\rlap{\thepage}\hfil Counterexamples to the Carnahan--Urano conjecture\hfil}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\M}{\mathbb M}\newcommand{\R}{\mathbb R}
\newcommand{\V}{V^\natural}\newcommand{\T}{\mathcal T}
\newcommand{\rep}{\operatorname{Rep}}\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\im}{\operatorname{im}}
\newcommand{\vac}{\mathbf1}\newcommand{\orb}{\mathcal O}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Fq}{\mathbb F_4}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\begin{document}
\title{Counterexamples to the Carnahan--Urano conjecture}
\author{Tomi Blanchard}
\author{Selim Chehimi}
\begin{abstract}
We give counterexamples to the Carnahan--Urano conjecture for elementary abelian subgroups of the Monster of orders eight and sixteen. Iterated Tate cohomology in characteristic two gives two series whose growth at the cusp zero excludes every finite level Hauptmodul. We compute them by identifying the integral forms of two fixed-point vertex operator algebras.
\end{abstract}
\maketitle
\vspace{-11pt}
\section{Introduction}
Let $\M$ be the Monster and let $M_\Z$ be a graded Monster-stable integral form of the Moonshine vertex operator algebra $M=\V$, self-dual for the invariant bilinear form normalized by $(\vac,\vac)=1$. Write $M_{n,\Z}$ for its part of weight $n$.

For $G\leq\M$, the Green ring $\rep_\Z(G)$ is the group completion of the isomorphism classes of torsion-free $\Z[G]$-modules of finite rank under direct sum, with multiplication induced by tensor product over $\Z$. The subring $\rep^\natural_\Z(G)$ is generated by the indecomposable summands of the $M_{n,\Z}$ and closed under Adams operations \cite[Definition 2.1]{CU}.

The conjecture of Carnahan and Urano \cite[Conjecture 1.1]{CU} concerns subrings of $\C$. Over $\Z$ it asserts that for every ring homomorphism $\phi\colon\rep^\natural_\Z(G)\to\C$ the series
\[
 T_\phi(\tau)=\sum_{n\geq0}\phi([M_{n,\Z}])q^{n-1},\qquad q=e^{2\pi i\tau},
\]
is a finite level Hauptmodul. This means that $T_\phi$ generates the function field of the compactified genus-zero quotient of the upper half-plane by a discrete subgroup of $\mathrm{SL}_2(\R)$ containing $\Gamma_0(N)$ for some $N$.

\begin{theorem}\label{main}
For $i=3,4$ there are subgroups $P_i\leq\M$ isomorphic to $(\Z/2\Z)^i$ and unital ring homomorphisms $\phi_i\colon\rep_\Z(P_i)\to\Z$ for which $T_{\phi_i}$ is not a finite level Hauptmodul. The same subgroups and maps work for every $M_\Z$ as above.
\end{theorem}

For instance, the map on the group of order sixteen gives the eta quotient
\[
 T_{\phi_4}(\tau)=\frac{\eta(4\tau)\eta(8\tau)^3}
 {\eta(2\tau)^2\eta(16\tau)\eta(32\tau)}
 =q^{-1}+2q+4q^3+8q^5+O(q^7).
\]
Restriction to $\rep^\natural_\Z(P_i)$ gives the claimed counterexamples. Precomposition with restriction of representations from $\M$ to $P_i$ gives counterexamples for the Monster itself. The examples leave the cyclic case open.

The obstruction is visible at one cusp. If $f=q^{-1}+O(q)$ is a finite level Hauptmodul and $\log|f(i/t)|\sim 2\pi\alpha t$ as $t\to\infty$ for a positive rational $\alpha$, then $1/\alpha$ is an integer. Our series give $1/\alpha=64/5$ and $256/5$.

The two maps differ by one application of Tate cohomology. On the Leech lattice side the additional involution forces the momentum to vanish and replaces arbitrary partitions by self-conjugate partitions. On the Moonshine side the main issue is to justify that this calculation survives reduction modulo two. The key is to recover the integral fixed algebra from the orbit sums of shortest lattice vectors.

Existence of $M_\Z$ is due to Carnahan \cite[Theorem 3.22]{C}. Appendix~\ref{exist} gives an alternative construction from the form of Borcherds and Ryba over $\Z[1/2]$. Appendix~\ref{field} explains the need for roots of unity in the fixed-algebra comparison.

\section{An obstruction at the cusp zero}\label{cusp}

\begin{lemma}\label{growth}
If a finite level Hauptmodul $f=q^{-1}+O(q)$ satisfies
\[
 \lim_{t\to\infty}\frac{\log |f(i/t)|}{2\pi t}=\alpha\in\Q_{>0},
 \qquad\text{then}\qquad 1/\alpha\in\Z .
\]
\end{lemma}
\begin{proof}
The generator $f$ has a single pole on the compact curve. Since $\alpha>0$, the cusp $0$ is equivalent to $\infty$. Some element $\gamma=\left(\begin{smallmatrix}a&b\\c&0\end{smallmatrix}\right)$ of the group takes $0$ to $\infty$, whence $f(i/t)=f(a/c+it/c^2)$ and $c^2=1/\alpha$. Write $T(\tau)=\tau+1$. Then $T\gamma T\gamma^{-1}$ has trace $2-c^2\in\Q$. Since the group is discrete, its subgroup $\Gamma_0(N)$ has finite index by finite covolume. The trace of a suitable positive power of the product is thus an integer. As a function of $2-c^2$ it is a monic polynomial over $\Z$, so $c^2\in\Z$.
\end{proof}
Write $\eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n)$. For $\mathcal D=(2,2,4,4,4,8)$, counted with multiplicity, and the rank-six fixed lattice $L$ of Section~\ref{reading}, put
\begin{equation}\label{values}
 F_3=\frac{\sum_{\lambda\in L}q^{(\lambda,\lambda)/2}}{\prod_{d\in\mathcal D}\eta(d\tau)},
 \qquad
 F_4=q^{-1}\prod_{d\in\mathcal D}\prod_{m\ge1,\ m\ {\rm odd}}(1+q^{dm})
 =\frac{\eta(4\tau)\eta(8\tau)^3}{\eta(2\tau)^2\eta(16\tau)\eta(32\tau)} .
\end{equation}
Both start with $q^{-1}+O(q)$. By inversion, $\log\eta(di/t)=-\pi t/(12d)+O(\log t)$, and the theta factor grows polynomially by Poisson summation. Thus
\[
 \alpha_3=\frac{1}{24}\sum_{d\in\mathcal D}\frac1d=\frac5{64},
 \qquad
 \alpha_4=\frac1{24}\left(1+\frac1{16}+\frac1{32}-\frac14-\frac38\right)=\frac5{256}.
\]
The reciprocals $64/5$ and $256/5$ violate Lemma~\ref{growth}. Thus Theorem~\ref{main} will follow once we realize \eqref{values}.

\subsection{The ring homomorphisms}In characteristic two put $\T_s W=\ker(1+s)/\im(1+s)$ for an involution $s$. The natural map $\T_s W\otimes\T_s W'\to\T_s(W\otimes W')$ on fixed representatives is an isomorphism. A boundary times a fixed vector is a boundary, and the only Jordan blocks are trivial or regular. A regular block tensored diagonally with anything is free. The map respects commuting operators, and a permuted basis leaves exactly its individually fixed labels.

For elementary abelian groups $P_3=\langle j,x,y\rangle$ and $P_4=\langle j,z,x,y\rangle$ on the indicated generators, set
\begin{equation}\label{phimaps}
\begin{aligned}
 \phi_3([A])&=\dim_{\F_2}\T_y\T_x\T_j(A/2A),\\
 \phi_4([A])&=\dim_{\F_2}\T_y\T_x\T_z\T_j(A/2A).
\end{aligned}
\end{equation}
We apply $\T_j$ first. Reduction has finite dimension even for a torsion-free module of finite rank, since a rational dependence of lifts can be cleared with an odd coefficient. By the tensor isomorphism both rules are unital, additive and multiplicative, so extend to the Green rings.

\section{Four involutions of the Leech lattice}\label{lattice}
We use twelve copies of $A_2$ with simple roots $a_i,b_i$, indexed by $\F_{11}\cup\{\infty\}$. Write $A=A_2^{12}$, $w_i=(2a_i+b_i)/3$ and $H=\sum_i(a_i+b_i)$. Let $C$ be the ternary span of the eleven indicators
\[
 B_s=\{\infty\}\cup(s+\{1,3,4,5,9\}),\qquad s\in\F_{11}.
\]
Distinct rows meet in three positions by counting differences. The minor on rows and columns $0,\ldots,5$ is $-1$, giving $C=C^\perp$. Thus weights are divisible by three.

Each triple meets some row once. Counting incidences and pairs gives $3+3t$ such rows for a finite triple contained in $t$ rows. It is three for a triple through $\infty$. No word of weight three can therefore be orthogonal to every row. The minimum is six. The row sum is twice the all-ones word. Put
\[
 N=A+\Big\{\sum_i c_iw_i:c\in C\Big\},\quad
 N_0=\{v\in N:(v,H)\in3\Z\},\quad
 \Lambda=N_0+\Z u,\qquad u=H/3-a_0 .
\]
The code gives an even unimodular $N$ of index $3^6$ over $A$. Only $A$ contributes roots since a nonzero glue site costs at least $2/3$ in squared length. None survive in $N_0$ since their pairings with $H$ are $\pm1,\pm2$. Both neighbours have index three over $N_0$, with $u^2=4$, $3u\in N_0$ and $(u,N_0)\subset\Z$. In either outer coset every site costs at least $2/9$, since tripling gives a nonzero vector of $A_2$ there ($a_i+b_i\notin3A_2^*$). Thus $\Lambda$ is even unimodular and rootless, hence the Leech lattice.

In both $N_0$ and $\Lambda$ the vectors of squared length four, called short, generate. Indeed differences of simple roots on distinct sites and $a_i+b_i+a_j$ for $i\ne j$ generate $A\cap N_0$ since they identify all simple roots and kill three times their class. The lifts $\sum_{i\in B_s}w_i$ and, for $\Lambda$, $u$, finish the claim.

\subsection{The isometries}Use $r(a,b)=(b,-a-b)$ and $j(a,b)=(b,a)$ on each ordered root pair, $z=-1$, and the site permutations
\[
 x=(2\,8)(3\,4)(5\,9)(6\,10),\qquad y=(1\,7)(2\,3)(4\,8)(5\,9).
\]
They permute the $B_s$ by $(1\,5)(2\,6)(3\,9)(7\,8)$ and $(0\,4)(1\,5)(2\,8)(6\,7)$ respectively. The maps $r,j$ act on the glue by $+1,-1$. Both preserve $\Lambda$ since $(rH-H)/3=-\sum_i w_i\in N_0$, $jH=H$ and $a_0-b_0\in N_0$. We have $1+r+r^2=0$. The four commuting involutions are independent. Of the four generators only $j$ inverts $r$.

\section{An integral comparison}\label{comparison}
In the lattice VOA take the cocycle $\epsilon(s,t)=(-1)^{(s,rt)}$. It has the usual commutator since $r+r^{-1}=-1$. The maps $r,z,x,y$ lift without signs, and $j$ sends $e^s$ to $(-1)^{s^2/2}e^{js}$ since it transposes $\epsilon$. These lifts preserve the standard integral form and the indicated relations, since the sign depends only on squared length. Call the rotation lift $\rho$.

\subsection{The common fixed algebra}The order-three orbifold gives an identification
\[
 U=V_\Lambda^\rho=M^b,\qquad |b|=3 .
\]
See \cite[Lemma 2.2 and Theorem 4.4]{ALY}. The lift is unique up to torus conjugacy since $1-r$ is nonsingular. Both normalizers restrict onto $\Aut U$, with respective kernels $\langle\rho\rangle,\langle b\rangle$ by \cite[Proposition 3.3, (3-2)--(3-3)]{CLS}.

The signs with which a common automorphism acts by conjugation on $\rho$ and $b$ agree. Indeed the nine simple modules form the split fusion plane with weight $st/3$ modulo one by \cite[Theorems 5.13 and 5.16]{EMS} (twisted ground weight $4/3$, type zero). The nontrivial summands of the two extensions have integral weight, so they lie on the isotropic axes. Only the lattice summands contain vectors of weight one, so the axes are distinct. Thus each automorphism preserves both axes, acting by signs whose product is one. The involutions inject together into $\Aut U$ and lift together to the Monster by taking a Sylow two-subgroup of the order-$48$ preimage. We retain the same letters for their lifts and write $P_3=\langle j,x,y\rangle$, $P_4=\langle j,z,x,y\rangle$. In particular $jbj^{-1}=b^{-1}$, and $x,y,z$ centralize $b$.

\subsection{The integral fixed algebras}
Let $R=\Z[1/3,\omega]$ for a primitive cube root $\omega$. Complex conjugacy of actions does not determine their reductions. For instance, on $\Q^4$ with its usual dot product the involution $(12)(34)$ preserves both $\Z^4$ and the lattice generated by the columns of
\[
 \frac12\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
 \end{pmatrix}.
\]
Both lattices are self-dual. In the second basis the involution acts diagonally with entries $1,1,-1,-1$. The two Tate dimensions modulo two are therefore $0$ and $4$. In the following proposition it is the vertex product that fixes the integral scales.

\begin{proposition}\label{comparison-prop}
Under the identification of the complex fixed algebras we have
\begin{equation}\label{rigid}
 B=(V_{\Lambda,\Z}\otimes R)^\rho=(M_\Z\otimes R)^b=D .
\end{equation}
The equality respects the four involutions.
\end{proposition}
\begin{proof}
Both lattices are perfect for the same normalized pairing by averaging, using \cite[Lemma 2.43]{C} for the standard lattice VOA. Both normalized pairings restrict to the same form since the fixed algebra is simple and of CFT type with weight-one space zero. Both are $\Aut U$-stable. This follows from the Monster action for $D$. For $B$, each lattice normalizer element has a unique signed lift normalizing $\rho$, since $1-r$ is invertible on sign characters. The remaining torus factor is fixed by $r$, hence belongs to $A_3=\operatorname{Hom}(\Lambda/(1-r)\Lambda,\mu_3)$ since $(1-r)(1-r^2)=3$.

For short $s$ set $X_s=(1+\rho+\rho^2)e^s$. Its $A_3$-character singles out its line in $U_2$. It is nontrivial since $(1-r)\Lambda$ has minimum squared length twelve. If short $t$ has the same label, each $(s-r^i t)^2$ is zero or at least twelve, yet their sum is $24$. Thus $t$ is a rotation of $s$. The momentum-zero oscillators have trivial label.

Since $|A_3|=3^{12}$, character projection is integral over $R$. The intersection of $D$ with this line is $R c X_s$, $c\in\C^\times$, as $R$ is a localized Eisenstein PID. The involution $z$ gives the same scale on $X_{-s}$. Since $(X_s,X_{-s})=\pm3$, perfectness gives $c^2\in R^\times$. Crucially, $(X_s)_1 X_s=2X_{-s}$ since $(s,rs)=-2$ and both orders have positive sign. Hence $d=2c\in R$. As $d^2=4c^2$ and $R/2R=\Fq$, we get $d\in2R$ and $c\in R^\times$, without assuming a common rational structure.

Let $B_0\subset B\cap D$ be the vertex algebra generated by the $X_s$ over $R$. By Lemma~\ref{gen} below and averaging, $B_0$ surjects onto $B/\mathfrak p B$ for every maximal $\mathfrak p$. Nakayama in each weight gives $B=B_0\subset D$. Perfectness forces equality, proving \eqref{rigid}. The four actions agree by construction of the lifts.
\end{proof}

\section{Evaluation of the two series}\label{reading}
\begin{proof}[Proof of Theorem~\ref{main}, assuming Lemma~\ref{gen}]
Over $k=R/2R$ take $g=b$ or $\rho$. The projector $e=1+g+g^2$ induces $\T_j W\simeq\T_j(W^g)$, since it commutes with $j$ and $v-ev=(1+j)gv$ for $jv=v$. The inclusion is also injective on Tate spaces, since applying $e$ to a boundary gives a boundary in $W^g$. This comparison respects $x,y,z$. Thus \eqref{rigid} transfers both calculations to the lattice VOA, since extending the residue field preserves dimensions.

The $3a_i,3b_i$ are a basis at two since $[\Lambda:3A]$ is odd. Thus there are 24 independent symmetric-function alphabets for the oscillators and one label per momentum in $\Lambda$. Signs disappear. For $j,x,y$ the surviving labels are $L=\Lambda^{j,x,y}$ and one partition per orbit of alphabets. Site orbit sizes are $1,1,2,2,2,4$ and $j$ doubles them, giving $\mathcal D$ and $\operatorname{rank}L=6$. Each partition on an orbit of length $d$ contributes $\prod_{n\geq1}(1-q^{dn})^{-1}$. Since $\sum_{d\in\mathcal D}d=24$, the shift by $q^{-1}$ gives precisely $F_3$.

For the second map use the Schur basis in all 24 alphabets \cite[proof of Theorem 5.3]{BR}. The map $z$ negates momentum and transposes each partition modulo two, by inversion of the complete-function series and the dual Jacobi--Trudi identity. Thus only momentum zero and self-conjugate partitions remain. Their diagonal hooks are distinct odd parts. Counting them gives the product for $F_4$. The eta expression follows by applying
\[
 \prod_{m\geq1,\ m\ {\rm odd}}(1+X^m)
 =\prod_{n\geq1}\frac{(1-X^{2n})^2}{(1-X^n)(1-X^{4n})}
\]
to $X=q^d$. The obstruction in Section~\ref{cusp} now applies to both series.
\end{proof}

\section{Generation away from three}\label{generation}
The remaining point is to generate the integral fixed algebra after reduction. The same argument will apply to $N_0$ in Appendix~\ref{exist}.
\begin{lemma}\label{gen}Let $k$ be any residue field of $R$, of characteristic $\ell\ne3$. Let $J=\Lambda$ or $N_0$. Take a rotation-stable, negation-stable set $S$ of short generators containing the two-site shorts. The $X_s$, $s\in S$, generate $(V_{J,\Z}\otimes k)^\rho$ as a vertex algebra.

\end{lemma}
\begin{proof}
We first produce operators which distinguish three possible momentum orbits in a product. We then choose a path of short vectors along which the desired orbit is separated at every step.

\lead{Separating momenta.}The roots $a_i,b_i$ are a basis locally, since $3A\subset J$ has index a power of three. Write $a_i=u_i+v_i,\ b_i=\omega u_i+\omega^2v_i$. These $u_i,v_i$ are dual isotropic bases with eigenvalues $\omega,\omega^2$. Write a momentum as $t\cdot u+t'\cdot v$ after reduction. For a short vector both components are nonzero. Indeed $t^Tt'=2$ for odd $\ell$, and at two they are conjugate and the vector is indivisible by two.

For $s$ of coordinates $(t,t')$ the lattice field formula gives
\[
 (X_s)_1 X_{-s}=3\sum_{i,j} t_i t'_j u_i(-1)v_j(-1)\vac .
\]
Only opposite pairs contribute, since for the other pairs the inner product is $2$. Sum $(s(-1)^2+s(-2))/2$ over the three rotations before reduction. The linear terms and the two pure squares cancel. For $s=a_i-r^d a_j$, $d=0,1,2$, the three matrices yield both off-diagonal units and the diagonal sum by Fourier inversion. Subtracting two such diagonal sums gives a diagonal difference. Hence their span contains $\mathfrak{sl}_{12}(k)$, also in characteristic two.

For $F$ traceless the mode of index one of the corresponding state preserves the generated algebra. With $Y(v,z)=\sum_n v_n z^{-n-1}$ this operator is $D_0(F)$, where
\[
 E_{ij}(n)={:}u_i(-n)v_j(n){:},\qquad D_a(F)=\sum_{i,j,n} n^a F_{ij}E_{ij}(n),\qquad 0^0=1 .
\]
The Heisenberg relations give
\[
 [E_{ij}(n),E_{rs}(m)]=n\delta_{nm}(\delta_{jr} E_{is}(n)-\delta_{is} E_{rj}(n)),
\]
since normal-ordering constants cancel. Thus $[D_0(F),D_a(G)]=D_{a+1}([F,G])$. Every traceless matrix is a sum of brackets of traceless matrices, by the matrix-unit identities. Induction now gives stability under every $D_a(F)$.

Now $D_0(F)-D_{\ell-1}(F)$ retains precisely frequencies divisible by $\ell$. Its terms commute. On weight $h$ only $|n|\le h$ occur. Take a power $|k|^b>h$. Frobenius separates the summands. For $n\ne0$ the positive modes move right and lower weight by more than $h$. Thus only the zero frequency survives, acting by the scalar $(t')^TFt$, unchanged by this power. These scalars determine $t(t')^T$, since two such matrices agreeing against traceless matrices differ by a scalar matrix, necessarily zero by rank. Polynomial interpolation thus projects onto each label, weight by weight. Labels are constant on rotation orbits.

\lead{Following one product.}Write $\orb=1+\rho+\rho^2$. For a state $v$ of momentum $m$, expand $Y(X_s,z)\orb v=\sum_{i=0}^2\orb Y(e^{r^is},z)v$. For coordinates $(x,x'),(t,t')$ of $m,s$, their matrices are $(x+\omega^i t)(x'+\omega^{-i}t')^T$. If $x,t$ are independent, reduction of the first factor modulo $kt$ separates the term $i=0$ since $t'\ne0$. The same holds with the coordinates interchanged. If both coordinates of $m+s$ vanish, only the aligned term has zero matrix, since for $i=1,2$ the two factors are nonzero multiples of $t,t^\prime$. Thus each of these steps can be isolated by the projections above.

\lead{One detour.}Write $\bar m$ for the first coordinate. Call a path admissible if it starts with any generator and every later step can be isolated. For any word of sum $m$ in $S$ and $t\in S$, we can reach $m+t$ if $\overline{m+t}\ne0$. Induct on the word length. The empty word gives $X_t$. For the induction step write the target $d=m+a+t$ with $a,t\in S$ and $\bar d\ne0$. Choose $c\in S$ with
\[
 \bar c\notin\operatorname{span}_k\{\bar m,\bar a,\bar t\}.
\]
Four directions $a_i-a_\infty$, $0\le i<4$, suffice since their first four entries are unit vectors. Reach $m+c$ by induction, then append $a,t,-c$. The first two steps are independent because of $\bar c$, and the last because $\bar d\ne0$ and $\bar c$ lies outside its line.

For a target with zero first coordinate, reserve a final step whose second coordinate is independent of the target's second coordinate, or any step if both vanish. The same four directions work in the second coordinate. The preceding point has nonzero first coordinate.

\lead{Oscillators.}At the last point with nonzero first coordinate insert arbitrary loops $c,-c$ with $\bar c$ outside its line. Both steps are independent. The available directions span $J/\ell J$. Indeed the excluded line can affect two-site differences on at most one support pair. For each site choose a partner avoiding this pair. Varying the first root among $a_i,b_i,-a_i-b_i$ in two-site differences gives differences of determinant three on that site.

Apply the projected fields along such a path from the vacuum. This gives every coefficient of the orbit sum of the aligned ordered product. By the lattice product formula (\cite[\S4]{McR}), removing the common signed factor $\pm\prod_{i>j}(z_i-z_j)^{(s_i,s_j)}$ gives
\[
 \orb\left(\prod_i H_{s_i}(z_i)e^\lambda\right),\qquad
 H_s(z)=\exp\left(\sum_{n>0}s(-n)z^n/n\right),\qquad \lambda=\sum_i s_i .
\]
Form the integral coefficients before reduction. Invert in iterated Laurent series, a finite sum per coefficient. Set unused degrees and return degrees to zero. Loop directions give all oscillator monomials by \cite[Proposition 4.7]{McR}. Indeed $H_{v+w}=H_vH_w$ makes the change of generators triangular by degree, with invertible linear part for a basis at $\ell$. This gives all orbit sums, spanning since $3$ is a unit. \end{proof}

\appendix
\section{Construction from two commuting elements of class 3B}\label{exist}

We give a separate existence argument for the integral form used in Theorem~\ref{main}. It uses Lemma~\ref{gen} on a sublattice of index three. We start from the self-dual Monster form over $\Z[1/2]$ of Borcherds and Ryba \cite[Theorem 3.2]{BR}, which fixes a rational model $M_\Q$. We use no integral identification of the Moonshine and Leech fixed algebras at two.

\begin{proposition}\label{integral}
There is a self-dual Monster-stable $\Z[1/3]$-form in $M_\Q$ whose $b$-fixed algebra becomes the standard $\rho$-fixed Leech form over $R$. Its intersection with the Borcherds--Ryba form is a self-dual Monster-stable integral form.
\end{proposition}

\subsection{The first fixed algebra}
Put $K=\Q(\omega)$, $R=\Z[1/3,\omega]$ (a localization of the Euclidean Eisenstein ring) and $U_b=M^b$. Write $N_b=N_{\M}(\langle b\rangle)$. The inverse image $E$ in $N_b$ of the character group $A_3$ of Section~\ref{comparison} is extraspecial of order $3^{13}$ with
\[
 Z(E)=C_{N_b}(E)=\langle b\rangle,\qquad E=O_3(N_b),
\]
by \cite[Proposition 3.3]{CLS}. It follows that $\Aut U_b$ has trivial centre. Indeed, a lift of a central element acts trivially on $E/Z(E)$ and hence on $Z(E)$ by commutators. It acts on $E$ by an inner automorphism, since the commutator pairing identifies $E/Z(E)$ with its dual. The centralizer formula puts the lift in $E$, and the image of $z=-1$ inverts $E/Z(E)$, leaving no nonidentity central class.

\lead{Field of definition.}Every automorphism on the lattice side of $U_b$ is defined over $K$ and preserves the standard $R$-form, by the signed normalizer and the characters. Every one on the Monster side is defined over $\Q$, by restriction. If $f\colon V_\Lambda^\rho\to U_b$ is the complex identification and $\sigma\in\Aut(\C/K)$, conjugating $fgf^{-1}$ for each lattice-side automorphism $g$ shows that $f^{-1}\sigma(f)$ is central. Thus $f$ is defined over $K$ in every weight. Its standard image $A\subset U_b$ is independent of $f$. It is stable under $\Gal(K/\Q)$, since conjugation only changes the identification. The same applies to every conjugate of $b$.

\lead{Which characters lift together?}Set $T=\Lambda/(1-r)\Lambda$. The form
\[
 \beta(s,t)=(s,(1-r)t)\bmod 3
\]
is alternating since $(s,(1-r)s)=3s^2/2$, and perfect by unimodularity and $(1-r)(1-r^2)=3$. Write $t_s(e^\lambda)=\omega^{\beta(s,\lambda)}e^\lambda$, acting identically on oscillators. Two such characters lift to commuting elements of $E$ precisely when their labels pair to zero.

To verify the pairing, we use the twisted module. In the $\rho$-twisted module the finite factor carries a central extension with commutator $\omega^{((r-r^2)s,t)}$ by \cite[Section 5.2, pp.~28--29]{CLS}. This exponent is $-\beta(s,t)$ modulo three. Conjugating the twisted field of $e^\lambda$ by the operator for $-s$ multiplies it by $\omega^{\beta(s,\lambda)}$, since all Heisenberg terms commute with that operator. The operator preserves integral weights. On this irreducible $U_b$-summand it therefore agrees with a Monster lift up to a scalar by Schur's lemma. Scalars disappear in commutators and $b$ acts faithfully there. This proves the criterion.

\subsection{A second element of class 3B}\label{second}
Take $p=2a_0+b_0\in N_0$. Since $(1-r)p=3a_0$ and $(a_0,u)=1/3-2$,
\[
  \beta(p,\lambda)=-(3a_0,\lambda)\bmod3,\qquad
  \ker(\beta(p,-)\text{ on }\Lambda)=N_0 .
\]
Lift $t_p$ to $h\in E$. A lift of $z$ centralizes $b$ and takes $h$ to $h^{-1}b^d$. Multiplying $h$ by $b^m$ with $2m+d=0\bmod3$ makes the lift of $z$ invert $h$. Then $h^3\in\langle b\rangle$ is fixed and inverted, so $H'=\langle b,h\rangle\simeq C_3^2$. We have
\[
 W=M^{H'}=V_{N_0}^{\rho}.
\]
Here and below the equality uses $f$. Over $R$ the oscillator lattices for $N_0$ and $\Lambda$ coincide since the index is three. Consequently $A^h$ is the standard form on $W$.

\lead{Check of conjugacy.}The space $(U_b)_2$ has $144$ oscillator states and $196560/3=65520$ orbits of short vectors. The shell size also follows from $\Theta_\Lambda=E_4^3-720\Delta$. Thus the trace of $b$ on $M_2$ is $65664-(196884-65664)/2=54$, using the pairing of opposite eigenspaces.

In $N_0$ two roots on distinct sites give $\binom{12}2\cdot18=1188$ short vectors since three roots have each nonzero $H$-residue. All other shorts have glue of weight six.

By the dual minimum, five zero positions impose five independent conditions on the code. Thus each five-set lies in the zero sets of two nonzero words, each counted six times. This gives $2\binom{12}5/6=264$ words with $3^5$ shortest lifts each, since the three shortest representatives per occupied site have distinct $H$-residues.

There are therefore $65340/3=21780$ fixed orbit vectors. The other two $h$-eigenvalues have equal multiplicities by negation. On each of the two nontrivial $b$-spaces the trace of $h$ is zero, since conjugation inside $E$ multiplies its action there by a nontrivial cube root. Hence
\[
 \tr(h\mid M_2)=144+21780-\tfrac12(65520-21780)=54 .
\]
On $M_2=1+196883$ the values for $3A,3B,3C$ are $783,54,0$ by the character table in \cite[Table 7.2]{Gan}. So $b,h$ are conjugate. Transport the standard form by a conjugating element to get $B\subset M^h$. It is independent of this choice. We will show $A^h=B^b$.

\subsection{Equality on the intersection}
Both forms on $W$ are perfect by averaging. They are stable under the common normalizer $N_b\cap N_h$, so in particular under the lift of $z$ chosen above and the $t_s$ for $s\in p^\perp\subset T$. The commutator criterion above ensures this last assertion. The character label of $X_\lambda$ for the restricted character group now records $\lambda$ modulo
\[
 (1-r)\Lambda+\Z p=(1-r)N+\Z(1-r)u .
\]
Indeed $p=(1-r)(a_0+b_0)$ and $a_0+b_0$ generates $N/N_0$. Some labels collide. We isolate enough lines to generate the rest.

\lead{Mixed words.}Call a word mixed if it has three entries $1$, three $-1$, and six zeroes. If a short vector $\lambda\in N_0$ has such a glue word $c$, its restricted character is nontrivial and singles out $X_\lambda$ in $W_2$. To see this, $(1-r)N$ has zero glue and $(1-r)u$ has all-ones glue. Changing $c$ by either nonzero constant gives weight nine, impossible for a short vector. So another short vector $\mu$ with the same label has the same glue and $\lambda-\mu\in(1-r)N$, since $3u\in N$.

On the six occupied sites write $\lambda_i=c_i r^{d_i}w_i$ and $\mu_i=c_i r^{e_i}w_i$. The glue of $(\lambda-\mu)/(1-r)$ on site $i$ is $c_i(e_i-d_i)$, by summing a geometric progression and using trivial rotation on glue. It belongs to $C$ and is supported on the same six sites. It must be a multiple of $c$, since cancelling one coordinate otherwise violates the minimum. Thus $e_i-d_i$ is constant, proving the claim.

The $K$-line $K X_\lambda$ is thus isolated by integral projectors. The lift of $z$ gives the same scale on its opposite line. Since the pairing is a unit, both scales have valuation zero at every prime of $R$. Thus both forms contain $X_\lambda$.

\lead{Recovering the remaining generators.}The mixed words span $C$ and cover every pair of sites. The differences $B_s-B_t$ for $s\ne t$ are mixed, and $B_i-B_0$ for $1\le i\le5$ span the kernel of the infinity coordinate. Translations and square multipliers preserve this family and are transitive on unordered finite pairs since $-1$ is a nonsquare. The mixed word $B_2+B_4-B_5$ and its translates handle $\infty$.

On any two chosen sites take roots whose $H$-residues cancel. They occur as the difference $\lambda-\mu$ of two shortest lifts of one mixed word through those sites, equal elsewhere. Indeed the six ordered differences of three shortest representatives give all six roots, and the remaining four sites allow the common residue to be set to zero. Now
\[
  (\lambda,\mu)=2,\qquad (\lambda,r^{\pm1}\mu)\le0,
  \qquad (X_\lambda)_1 X_{-\mu}=\pm X_{\lambda-\mu}.
\]
After either rotation at most two sites agree and the other occupied sites contribute $-1/3$ each. We now have every two-site short and the mixed lifts. Together they generate $N_0$. Lemma~\ref{gen}, Nakayama in each weight and perfectness yield $A^h=B^b$.

\subsection{Gluing along the common algebra}
Grade $M_K$ by the two characters of $H'$ so that $A$ lies on the horizontal axis and $B$ on the vertical. They split integrally since $3$ is a unit and $\omega\in R$. Denote the common origin by $O=A^h=B^b$. Take
\[
  D=\operatorname{span}_R\{a_n d:a\in A,\ d\in B,\ n\in\Z\}\subset M_K .
\]

\lead{Associativity.}For homogeneous vectors we will use
\begin{equation}\label{iterate}
 u_p(v_q w)=
 \sum_{i=0}^{k-q-1}\sum_{j=0}^{l}
 \binom{p-l}i\binom lj
 (u_{p-l-i+j}v)_{q+l+i-j}w ,
\end{equation}
where $l\ge0$, $u_nw=0$ for $n\ge l$ and $v_nw=0$ for $n\ge k$. This is ordinary weak associativity multiplied by $(x+z)^{p-l}z^q$ and read at the double residue. Expand this power in nonnegative powers of $z$. On the product side the terms $i\ge k-q$ contribute zero before associativity. Apply the identity to the truncated multiplier and expand $(x+z)^l$ on the iterate side. Compare \cite[Lemma 2.36]{C}. Every coefficient is integral.

\lead{Closure.}Both axes contain the vacuum and conformal vector. The restrictions of $D$ to the axes are exactly $A,B$ since a horizontal product requires its vertical input in $O$, and conversely. Equation \eqref{iterate} gives stability under all modes from $A$. Divided translations preserve $D$ by the translation formula on a product, since they preserve each axis. Skew symmetry therefore identifies the spans in the two orders. This gives stability under $B$ as well, and the ordinary iterate formula then gives closure under all modes from $D$.

\lead{Pairing and size.}The adjoint modes from $A$ are integral linear combinations of modes from $A$, by invariance and stability under $L(1)^j/j!$ on the standard fixed form. Thus $(a_n d,w)$ for $w\in D$ pairs $d$ with the vertical component of a vector of $D$, hence is integral. Each nonzero horizontal charge has weight-two vectors paired perfectly with the opposite charge. Indeed $(U_b)_2$ has dimension $65664$ and its zero charge has dimension $21924$ by Section~\ref{second}. Also $M_1=0$, so we can choose $a,a'$ of opposite charges with $a_3a'=\vac$.

For a homogeneous $v$ off the vertical axis, choose $a$ of opposite horizontal charge. Apply \eqref{iterate} to
\[
 v=v_{-1}(a_3a').
\]
Each $v_s a$ lies on the vertical axis over $K$, proving that $D$ spans. Since $D$ pairs integrally with a basis selected in each weight, it is finite free there. If $v$ belongs to the dual, all $a_s v$ pair integrally with $D$ by adjunction and therefore belong to $B$, which is perfect. By skew symmetry $v_s a\in B$ too. The same identity now puts $v$ in $D$. The vertical case follows directly by perfectness of $B$. The dual is graded since the projectors are integral. Thus $D$ is self-dual.

\lead{The lattice pairing.}Perfectness of the standard lattice form can also be seen directly. Pair the oscillator alphabets attached to a lattice basis with those for its \emph{negative} dual basis. In opposite momenta the pairing of exponential generators $H$ of Section~\ref{generation}, up to the unit sign for those momenta, has kernel
\[
 \prod_{i}\prod_{a,b}(1-x_{i,a}y_{i,b})^{-1}.
\]
Indeed $\alpha(n)^*=-\alpha(-n)$ and the negative dual cancels this sign. The Cauchy identity gives dual Schur bases. This proves unimodularity without positivity. Divided translations are integral by creation on the vacuum. Their adjoints give the divided positive M\"obius modes on the self-dual lattice, hence on its averaged fixed form.

\subsection{Monster symmetry and descent}

Let $D'$ be another self-dual $b$-stable $R$-form in the same $M_K$ with the same fixed part $A$. For the $b$-grading write $D=A\oplus D_+\oplus D_-$. Work locally at a maximal ideal of $R$ with uniformizer $\pi$. Choose a primitive $v\in (D_+)_2$ and $w\in (D_-)_2$ with $w_3v=\vac$. For $u\in D_+$, applying \eqref{iterate} to $u_{-1}(w_3v)$ shows that $D_+$ is the span of $a_n v$ with $a\in A$. Choose $m\in\Z$ making $\pi^m v$ primitive in $(D'_+)_2$. The same argument and duality give
\[
 D'_+=\pi^m D_+,\qquad D'_-=\pi^{-m}D_- .
\]
Taking instead $u\in D_-$ shows that $D_-$ is the span of products of two vectors of $D_+$. The analogous equality for $D'$ gives $2m=-m$, proving uniqueness after every localization, hence globally. The argument also works with $h$ in place of $b$.

\lead{The full Monster action.}Each element of $N_b$ preserves $A$ and the $b$-grading up to inversion, so it preserves $D$ by uniqueness. Likewise $N_h$ preserves $D$. These are distinct maximal subgroups. Maximality is the known $3B$ normalizer result, recorded for example in \cite{BW}. Distinctness follows from the intrinsic description of the two lines as the centres of the respective $3$-cores. Together they generate the Monster.

\lead{Descent.}The lattice $D$ is stable under $\Gal(K/\Q)$ because $A,B$ are. For conjugation $\sigma$, write $x\in D$ as $x=y+\omega w$, where
\[
 w=(x-\sigma x)/(\omega-\omega^2),\qquad y=x-\omega w .
\]
The denominator is a unit, so $y,w\in D\cap M_\Q$. This proves descent to $\Z[1/3]$ and perfectness descends by scalar extension. Intersect this lattice in each weight with the self-dual Monster form over $\Z[1/2]$ from \cite[Theorem 3.2]{BR}. The intersection recovers each lattice on the corresponding localization by clearing denominators. It is finite free by comparison with a rational basis. Closure and perfectness can be checked locally. This proves Proposition~\ref{integral}.\hfill$\square$

\lead{The descent on the lattice side.}There is a precise twist. Let $f$ be the complex identification above. Since $\Aut U_b$ is rational, $f^{-1}\bar f$ conjugates $\bar g$ to $g$ for every lattice-side automorphism $g$. The lift $z$ acts this way. It inverts the torus characters and commutes with the signed lifts, since their signs agree on $\lambda,-\lambda$ by the cocycle identity. Triviality of the centre gives $\bar f=fz$. Thus the fixed algebra over $\Z[1/3]$ is identified with
\[
 \{v\in(V_{\Lambda,\Z}\otimes R)^\rho:z\bar v=v\}.
\]
Appendix~\ref{field} explains why ordinary coefficient conjugation gives a different rational form. At two the field extension to $\F_4$ trivializes this twist, which is all the Green-ring calculation needs.

\section{The field of definition}\label{field}

The comparison in Proposition~\ref{comparison-prop} uses a primitive cube root of unity. We explain the obstruction to removing roots of unity for the standard lattice form of \cite[Definition 2.42]{C}. Throughout this appendix the lift is taken on that form, with ordinary scalar extension.

\begin{proposition}\label{positive}
Let $\Lambda$ be the Leech lattice and $p\in\{3,5,7,13\}$. Let $\sigma$ be an order-$p$ lift on the standard lattice VOA over $\Q$ of a fixed-point-free isometry $r$ of order $p$. Then $(V_{\Lambda,\Q})^\sigma$ admits no injective conformal VOA map to any Monster-stable rational form of $\V$. The same obstruction works over $\R$.
\end{proposition}

Thus for this standard form the proposed isomorphism in \cite[Conjecture 3.27]{C} fails after extension from $\Z[1/p]$ to $\R$ for the four odd primes.

\begin{proof}
Pick any $\lambda\in\Lambda$ of squared length four. In the standard lattice form take
\[
 X=\sum_{i=0}^{p-1}\sigma^i e^\lambda .
\]
This is a nonzero fixed primary vector of weight two. The momenta $r^i\lambda$ are distinct, and none is the negative of another since the order is odd. Modes add momenta. As weight zero has only momentum zero, it follows that
\[
 X_3X=0 .
\]
Here $Y(u,z)=\sum_n u_n z^{-n-1}$. This uses the lattice exponential basis of \cite[pp.~21--22]{C}. Any nonzero factors in the lift leave the argument unchanged. The same proof works when only the fixed subspace is defined over the ground field, by intersecting it with the span of the orbit exponentials.

In a Monster-stable real form, the primary space of weight two is absolutely irreducible of dimension $196883$ by the Griess decomposition \cite{Tui}. On it $v_3w=B(v,w)\vac$ defines a nondegenerate invariant symmetric form. Indeed this is the normalized VOA pairing in weight two, restricted to the orthogonal complement of the conformal vector, whose squared norm is $12$. Averaging any real inner product over the Monster gives a positive definite invariant form. By Schur's lemma $B$ is a nonzero real multiple of it. Hence $v_3v\ne0$ for every nonzero real primary $v$ of weight two. An embedding would preserve primarity and the third product, a contradiction. \end{proof}

\begin{proposition}\label{test}
Let $F\subset\C$ be a field. For $p$ and $\sigma$ as in Proposition~\ref{positive}, an isomorphism from the standard lattice fixed VOA over $F$ to the fixed VOA of an order-$p$ Monster element in a Monster-stable $F$-form requires $\zeta_p\in F$.
\end{proposition}
\begin{proof}
Over $\C$ the lattice fixed VOA has split fusion plane with weight $ij/p$ modulo one, by \cite[Lemma 3.2]{ALY} and \cite[Theorems 5.2 and 5.13]{EMS}. The twisted ground weight is $(p+1)/p$. Every nonidentity sector of the untwisted axis has weight one by the cyclotomic action on the Heisenberg space. The $p-1$ nontrivial Monster eigenspaces have integral weights and no weight one. They are distinct simple currents, hence exhaust the other isotropic axis off the origin. Every automorphism preserves that axis. By \cite[Theorem 2.1]{CLS} all automorphisms of the fixed VOA lift to the Monster and so are defined over $F$.

But $|\Lambda/(1-r)\Lambda|=\det(1-r)=p^{24/(p-1)}$. A character of order $p$ acts on lattice exponentials by their labels in this quotient and commutes with $\sigma$. Choose a label where it takes a primitive value. The orbit sum as above at that momentum is an $F$-vector with that eigenvalue, forcing $\zeta_p\in F$. This leaves the comparison over $\Z[1/3,\zeta_3]$ at $p=3$ intact. \end{proof}

\section*{Note on verification}
We used AI assistance in developing the arguments, checking calculations and preparing the manuscript. Selected algebraic steps were checked in Lean~4.37. The proofs in this paper are independent of these checks.

\end{document}